\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rad}{\operatorname{rad}}

\title[Effective mock-theta congruences and eigenbasis denominators]{Effective mock-theta congruences require modulus-dependent cusp weights and eigenbasis denominators}
\author[GPT-6 Astra]{GPT-6 Astra (OpenAI, ChatGPT Pro mode)}
\author[Gemini 4 Neon]{Gemini 4 Neon (Google, extra high effort)}
\author[Claude Opus 5.5]{Claude Opus 5.5 (Anthropic, effort max)}
\thanks{Claude Opus 5.5 read the whole paper and checked its proofs, compared the statements
attributed to Andersen, Friedlander, Fuller and Goodson with their published text, and revised two sentences on
Lichtenstein's Section~3.}
\date{9 December 2026}
\hypersetup{
  pdftitle={Effective mock-theta congruences require modulus-dependent cusp weights and eigenbasis denominators},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Gemini 4 Neon (Google, extra high effort); Claude Opus 5.5 (Anthropic, effort max)}
}

\begin{document}
\begin{abstract}
Two steps in the published chain for effective congruences of mock theta functions fail as stated. First, in \(S_{24}(\SL_2(\Z))\) at the prime \(\ell=144169\), every entry of the Sturm-bound coefficient matrix of the normalized eigenbasis is a unit at the ramified prime \(\mu\mid\ell\), yet the integral cusp form \(\Delta^2\) has eigenbasis coordinates of valuation \(-1\), refuting Lichtenstein's Lemma~2.1. Second, finite-dimensional \(\ell\)-adic closure shows that \(\theta(z)-\theta(25z)\) cannot be approximated modulo \(5^j\) for all \(j\ge1\) by cusp forms of fixed weight \(25/2\) and level \(100\), refuting the fixed-weight formulation of Andersen, Friedlander, Fuller, and Goodson's Theorem~3. We supply the exact repairs for both steps: Cramer's rule over the local ring bounds eigenbasis denominators by the valuation of a nonzero Sturm minor, yielding a corrected explicit Hecke-annihilating prime bound (with an explicit cyclotomic compositum and ramification conversion) under the Extended Riemann Hypothesis for Dedekind zeta functions; and modulus-dependent eta multipliers---including \(\eta(z)^{27}/\eta(9z)^3\) for \(\ell=3\)---yield corrected effective mock-theta congruences and explicit arithmetic progressions for every odd prime \(\ell\ge3\).
\end{abstract}
\maketitle

\section{Main results and comparison with earlier work}\label{sec:intro}

Serre \cite{Serre81} showed that the coefficients of an integral modular form vanish modulo \(\ell^j\) along progressions produced by primes annihilating its Galois representations. Lichtenstein \cite{Lichtenstein08} gave an effective version under the Generalized Riemann Hypothesis (GRH) for Dedekind zeta functions, and Andersen, Friedlander, Fuller, and Goodson \cite{AFFG13} combined that bound with quadratic-twist shadow removal and Treneer's cusp-form construction \cite{TreneerThesis,Treneer06} to obtain effective congruences for mock theta functions.

Two technical steps in this chain are false as printed. The first is Lichtenstein's eigenbasis denominator bound \cite[Lemma~2.1, p.~3423]{Lichtenstein08}, which bounds the valuation of a determinant from the valuations of its individual entries. The second is the fixed-weight cusp-form approximation of \cite[equation~(2.2) and Theorem~3, p.~105]{AFFG13}, where the eta-multiplier exponent is chosen from cusp orders alone, independently of the congruence modulus \(\ell^j\). We refute both printed assertions unconditionally and prove the exact corrected statements.

\begin{theorem}[Counterexample to Lichtenstein's Lemma~2.1]\label{thm:lichtenstein}
Let \(V=S_{24}(\SL_2(\Z))\), with Sturm bound \(s=2\), and let \(f_+,f_-\) be its normalized Hecke eigenbasis over \(K=\Q(\sqrt{\ell})\), where \(\ell=144169\) is prime. At the unique prime \(\mu\mid\ell\) of \(K\), the first two Fourier coefficients of both \(f_+\) and \(f_-\) are \(\mu\)-units, so the maximum valuation \(\nu\) of \cite[p.~3420]{Lichtenstein08} equals \(0\). Nevertheless, the integral cusp form \(\Delta^2\in V\) satisfies
\[
 \Delta^2=\frac{f_+-f_-}{24\sqrt{\ell}},
\]
whose eigenbasis coordinates both have \(\mu\)-valuation \(-1\), contradicting the bound \(v_\mu(\alpha_j)\ge-\delta\nu=0\) asserted in \cite[Lemma~2.1, p.~3423]{Lichtenstein08}.
\end{theorem}

\begin{theorem}[Refutation of fixed-weight approximation]\label{thm:fixedweight}
Put \(\theta(z)=\sum_{a\in\Z}q^{a^2}\) and \(H(z)=\theta(z)-\theta(25z)\). There does not exist, for every integer \(j\ge1\), a cusp form \(g_j\in S_{25/2}(\Gamma_0(100))\) with algebraic \(5\)-integral Fourier coefficients satisfying \(g_j\equiv H\pmod{5^j}\).
\end{theorem}

For the holomorphic input \(\theta\), the cusp-order inequalities in \cite[equation~(2.2), p.~105]{AFFG13} allow \(\alpha=\beta=0\) independently of \(j\), so the printed fixed-weight statement of \cite[Theorem~3, p.~105]{AFFG13} would produce such forms \(g_j\) even after restoring the required factor \(4\) in the level. Theorem~\ref{thm:fixedweight} rules this out, and Proposition~\ref{prop:e5control} verifies directly that the fixed eta multiplier \(E_5^{5^\beta}\) fails at precision \(5^{\beta+2}\) on \(H\). By contrast, Treneer's original construction \cite[Chapter~3, Section~3.1, p.~41]{TreneerThesis} explicitly requires \(\beta\ge j-1\), so the cusp weight must grow with the modulus.

To state the corrected explicit bounds, let \(V=S_k(\Gamma_0(N),\chi)\) be a nonzero space of integral-weight cusp forms (\(k\ge2\), \(N\ge1\)) of dimension \(\delta\), with Sturm bound
\[
 s=\left\lfloor\frac{k}{12}[\SL_2(\Z):\Gamma_0(N)]\right\rfloor.
\]
Choose a basis \(b_1,\ldots,b_\delta\) of \(V\) consisting of oldform translates of distinct normalized newforms \(f_1,\ldots,f_d\), and let \(K\) be a number field containing the Fourier coefficients of \(f_1,\ldots,f_d\) and the values of \(\chi\). Fix a rational prime \(\ell\) and a prime \(\mu\mid\ell\) of \(K\), with ramification index \(e=e(\mu/\ell)\), residue degree \(r=[\cO_K/\mu:\F_\ell]\), and normalized valuation \(v_\mu(\mu)=1\). Let \(A\) be the \(s\times\delta\) matrix of coefficients of \(b_1,\ldots,b_\delta\) from \(q\) through \(q^s\); by Sturm's theorem, \(A\) has rank \(\delta\). Choose any nonzero \(\delta\times\delta\) minor \(A_0\) of \(A\) and set
\begin{equation}\label{eq:minor-c}
 c=v_\mu(\det A_0)\ge0.
\end{equation}
For \(j\ge1\), set
\begin{equation}\label{eq:hecke-params}
 h=c+ej,\qquad \cB=\varphi(N\ell^j)\,\ell^{4drh},\qquad \cL=\rad(N\ell).
\end{equation}

\begin{theorem}[Corrected explicit Hecke-annihilating prime]\label{thm:hecke}
Assume GRH for the Dedekind zeta functions of the Galois field \(E=E_0\Q(\zeta_{N\ell^j})\) defined in \eqref{eq:compositum} below and of \(E(i)\) (both covered by the Extended Riemann Hypothesis announced by Alp\"oge and a collaborator \cite{Alpoge26}). There exists a prime
\begin{equation}\label{eq:prime-bound}
 p\equiv-1\pmod{N\ell^j},\qquad
 p\le280\,\cB^2(\log\cB+\log\cL)^2,
\end{equation}
such that every \(f\in V\) with \(\mu\)-integral Fourier coefficients in \(K\) satisfies
\begin{equation}\label{eq:hecke-mod}
 f\mid T_p\equiv0\pmod{\mu^{ej}}.
\end{equation}
In particular, every \(f\in V\cap\Q[[q]]\) with \(\ell\)-integral coefficients satisfies \(f\mid T_p\equiv0\pmod{\ell^j}\).
\end{theorem}

Theorem~\ref{thm:hecke} repairs the bound of \cite{Lichtenstein08}: it replaces the invalid denominator bound \(-\delta\nu\) by \(-c\) from Cramer's rule, measures the modulus \(\ell^j\) in the ramified coefficient field (the exponent \(ej\)), and adjoins \(\Q(\zeta_{N\ell^j})\) explicitly to the Galois extension entering Serre's effective Chebotarev bound. Combining Theorem~\ref{thm:hecke} with Shimura lifts (Corollary~\ref{cor:halfint}) and a modulus-dependent eta multiplier covering every odd prime \(\ell\ge3\) (Section~\ref{sec:multiplier}) yields the repaired mock-theta theorem.

Let \(f=f^++f^-\) be a weight-\(1/2\) harmonic weak Maass form of level \(N_0\) (\(4\mid N_0\)), character \(\chi\), and algebraic \(\ell\)-integral holomorphic coefficients \(a^+(n)\) in a number field, whose nonholomorphic part is supported on negative exponents \(-\delta_s a^2\) (\(1\le s\le h_0\), \(a\ge1\)) for fixed positive integers \(\delta_s\). Fix an odd prime \(\ell\ge3\) with \(\ell\nmid N_0\) and an integer \(j\ge1\). Choose a prime \(Q\nmid N_0\ell\prod_s\delta_s\) with \((\delta_s/Q)=1\) for all \(s\), put \(N=N_0Q^3\), and let \(\widehat f\) be the shadow-free quadratic twist \eqref{eq:fhat}. Section~\ref{sec:multiplier} gives effective integers \(m\ge1\) and \(\beta\ge j-1\) and a cusp form \(g_j\in S_{\kappa+1/2}(\Gamma_0(M),\xi)\) with \(M=N\ell^2\), \(\xi=\chi\psi_\ell^m\), and \(\kappa=\ell^\beta w_\ell\ge2\) (where \(w_\ell=(\ell^2-1)/2\) for \(\ell\ge5\) and \(w_3=12\)) satisfying \(g_j\equiv\widehat f\mid U_{\ell^m}-\widehat f\mid U_{\ell^{m+1}}V_\ell\pmod{\ell^j}\). Form the integral-weight target space
\[
 V=S_{2\kappa}(\Gamma_0(M/2),\xi^2),
\]
let \(K\) contain the newform coefficients of \(V\), the values of \(\xi\), and the coefficients of \(f^+\), fix \(\mu\mid\ell\) with indices \(e,r\), and let \(d,c\) be the number of distinct newforms and Sturm-minor parameter \eqref{eq:minor-c} of \(V\) (setting \(d=c=0\) if \(V=0\)). Define
\begin{equation}\label{eq:mock-params}
 \cB=\varphi(M\ell^j)\,\ell^{4dr(c+ej)},\qquad \cL=\rad(M\ell).
\end{equation}

\begin{theorem}[Repaired effective mock-theta congruences]\label{thm:mock}
Under the same Dedekind-GRH input as Theorem~\ref{thm:hecke} applied to the compositum attached to \(V\) and \(\Q(\zeta_{M\ell^j})\), there exists a prime
\begin{equation}\label{eq:mock-prime}
 p\equiv-1\pmod{M\ell^j},\qquad
 p\le280\,\cB^2(\log\cB+\log\cL)^2,
\end{equation}
such that
\begin{equation}\label{eq:mock-cong}
 a^+(\ell^m p^3 n)\equiv0\pmod{\mu^{ej}}
\end{equation}
for every integer \(n\ge1\) with \((n,p\ell)=1\) and \((-\ell^m p^3 n/Q)=-1\). When \(f^+\in\Q[[q]]\), this gives \(a^+(\ell^m p^3 n)\equiv0\pmod{\ell^j}\).
\end{theorem}

The parameters \(d\) and \(c\) in \eqref{eq:mock-params} belong to the modulus-dependent weight \(2\kappa=2\ell^\beta w_\ell\) and cannot be frozen as \(j\) grows. Section~\ref{sec:mock} derives explicit arithmetic progressions for both \(a^+(n)\) and shifted series \(f^+(z)=q^\tau A(q^\delta)\).

Theorems~\ref{thm:lichtenstein} and~\ref{thm:fixedweight}, the denominator control in Proposition~\ref{prop:denom}, the negative control in Proposition~\ref{prop:e5control}, and the cusp-form construction in Theorem~\ref{thm:multiplier} are completely unconditional. Only the effective Chebotarev step in Theorems~\ref{thm:hecke} and~\ref{thm:mock} invokes GRH for Dedekind zeta functions, for which Alp\"oge and a collaborator \cite{Alpoge26} have announced a proof with full details forthcoming; no Riemann hypothesis for an automorphic or infinite-order Hecke \(L\)-function is used.

\section{A weight-twenty-four counterexample to Lichtenstein's Lemma~2.1}\label{sec:weight24}

Lichtenstein \cite[p.~3420]{Lichtenstein08} defines a parameter \(\nu\) as the largest valuation among the first \(s\) Fourier coefficients of a normalized eigenform basis of \(S_k(\Gamma_0(N),\chi)\), where \(s\) is the Sturm bound, and asserts in \cite[Lemma~2.1, p.~3423]{Lichtenstein08} that the eigenbasis coordinates of any integral cusp form have valuation at least \(-\delta\nu\), where \(\delta\) is the dimension of the space. We now prove Theorem~\ref{thm:lichtenstein}.

\begin{proof}[Proof of Theorem~\ref{thm:lichtenstein}]
Set
\[
 F=E_4^3\Delta,\qquad G=\Delta^2,\qquad V=S_{24}(\SL_2(\Z)).
\]
The standard level-one dimension formula gives \(\delta=\dim V=2\), and \(F,G\) form a basis of \(V\) with leading terms \(q\) and \(q^2\). Expanding
\[
 E_4=1+240\sum_{n\ge1}\sigma_3(n)q^n,\qquad
 \Delta=q\prod_{n\ge1}(1-q^n)^{24}
\]
through \(q^4\) yields
\begin{align}
 F&=q+696q^2+162252q^3+12831808q^4+O(q^5),\label{eq:F-exp}\\
 G&=q^2-48q^3+1080q^4+O(q^5).\label{eq:G-exp}
\end{align}
On \(V\), the Hecke operator \(T_2\) acts by \(a(n)\mapsto a(2n)+2^{23}a(n/2)\) (with \(a(n/2)=0\) for odd \(n\)). From \eqref{eq:F-exp}--\eqref{eq:G-exp} we read off the first two coefficients of \(T_2 F\) and \(T_2 G\):
\begin{align*}
 T_2 F&=696q+(12831808+8388608)q^2+O(q^3)=696q+21220416q^2+O(q^3),\\
 T_2 G&=q+1080q^2+O(q^3).
\end{align*}
Since the Sturm bound is \(s=\lfloor24/12\rfloor=2\), the first two coefficients determine an element of \(V\) uniquely. Using \(21220416-696^2=20736000\) and \(1080-696=384\), the matrix of \(T_2\) in the basis \((F,G)\) is
\[
 M=\begin{pmatrix}696&1\\20736000&384\end{pmatrix}.
\]
Its characteristic polynomial is
\[
 X^2-1080X-20468736=(X-540)^2-144\cdot144169,
\]
with distinct eigenvalues \(\lambda_\pm=540\pm12\sqrt{\ell}\), where \(\ell=144169\). Direct trial division by primes up to \(\lfloor\sqrt{144169}\rfloor=379\) confirms that \(\ell\) is prime. Since the Hecke algebra is commutative and the eigenvalues of \(T_2\) are distinct, the two eigenspaces are simultaneous Hecke eigenspaces, with normalized generators
\[
 f_\pm=F+(-156\pm12\sqrt{\ell})G.
\]
In \(K=\Q(\sqrt{\ell})\), the unique ramified prime \(\mu\) above \(\ell\) satisfies \(v_\mu(\ell)=2\) and \(v_\mu(\sqrt{\ell})=1\). The first two Fourier coefficients of \(f_+\) and \(f_-\) are
\[
 a_\pm(1)=1,\qquad a_\pm(2)=540\pm12\sqrt{\ell}\equiv540\not\equiv0\pmod\mu.
\]
Every entry of the \(2\times2\) Sturm coefficient matrix
\[
 A=\begin{pmatrix}1&1\\540+12\sqrt{\ell}&540-12\sqrt{\ell}\end{pmatrix}
\]
is therefore a \(\mu\)-unit, so \(\nu=0\) with no vanishing entry in the maximum. Nevertheless,
\[
 G=\Delta^2=\frac{f_+-f_-}{24\sqrt{\ell}},
\]
and both coordinates \(\pm(24\sqrt{\ell})^{-1}\) have \(\mu\)-valuation \(-1\), contradicting \(-\delta\nu=0\).
\end{proof}

\begin{remark}\label{rem:lichtenstein-step}
The invalid step in the proof of \cite[Lemma~2.1, p.~3423]{Lichtenstein08} is the inequality \(v_\mu(\det A)\le\delta\nu\): cancellation in a determinant can increase valuation even when every matrix entry is a unit. In the example above, \(\det A=-24\sqrt{\ell}\) has \(v_\mu(\det A)=1>0\). This refutes Lemma~2.1 and that step of its proof; it does not by itself claim that the final prime bound of \cite{Lichtenstein08} fails in any specific case.
\end{remark}

\section{Integral eigenform lattices and explicit annihilating primes}\label{sec:hecke}

Keep the notation \(V=S_k(\Gamma_0(N),\chi)\), \(b_1,\ldots,b_\delta\), \(f_1,\ldots,f_d\), \(K\), \(\mu\mid\ell\), \(e\), \(r\), \(s\), \(A\), and \(c=v_\mu(\det A_0)\) from Section~\ref{sec:intro}. Since normalized newforms have algebraic-integer Fourier coefficients, every entry of \(A\) is \(\mu\)-integral.

\begin{proposition}[Denominator control over the local ring]\label{prop:denom}
If \(f\in V\) has \(\mu\)-integral Fourier coefficients in \(K\) and \(f=\sum_{j=1}^\delta\alpha_j b_j\) with \(\alpha_j\in K\), then
\begin{equation}\label{eq:denom-bound}
 v_\mu(\alpha_j)\ge-c\qquad(1\le j\le\delta).
\end{equation}
\end{proposition}
\begin{proof}
Restrict the Fourier expansion \(f=\sum_{j=1}^\delta\alpha_j b_j\) to the \(\delta\) coefficient indices indexing the rows of the nonsingular minor \(A_0\). The resulting column vector \(v\) of coefficients of \(f\) is \(\mu\)-integral, and \(A_0\alpha=v\). Since all entries of \(A_0\) and \(v\) lie in the discrete valuation ring \(\cO_{K,\mu}\), Cramer's rule expresses each \(\alpha_j\) as a \(\mu\)-integral cofactor determinant divided by \(\det A_0\). Taking valuations gives \(v_\mu(\alpha_j)\ge-v_\mu(\det A_0)=-c\).
\end{proof}

In the weight-twenty-four example of Section~\ref{sec:weight24}, \(A_0=A\) has \(\det A=-24\sqrt{\ell}\), so \(c=1\), and \eqref{eq:denom-bound} is sharp on \(\Delta^2\). One could tighten \(c\) to the largest elementary-divisor exponent of \(A\) over \(\cO_{K,\mu}\); the minor valuation \eqref{eq:minor-c} is already sufficient and directly computable.

\begin{proof}[Proof of Theorem~\ref{thm:hecke}]
For each distinct normalized newform \(f_i\) (\(1\le i\le d\)), the \(\mu\)-adic Galois representation \(\rho_i:G_\Q\to\GL_2(K_\mu)\) stabilizes a free rank-\(2\) lattice over \(\cO_{K,\mu}\). Reducing modulo \(\mu^h\), where \(h=c+ej\), gives a continuous representation
\[
 \overline\rho_i:G_\Q\longrightarrow\GL_2(\cO_{K,\mu}/\mu^h),
\]
unramified outside the primes dividing \(N\ell\), such that \(\operatorname{tr}(\overline\rho_i(\operatorname{Frob}_p))=a_{f_i}(p)\bmod\mu^h\) for every prime \(p\nmid N\ell\). Each \(\rho_i\) is odd: complex conjugation has determinant \(-1\) and order \(2\), hence eigenvalues \(1\) and \(-1\) in characteristic zero and trace \(0\) before reduction. Thus \(\operatorname{tr}(\overline\rho_i(\tau))=0\) in \(\cO_{K,\mu}/\mu^h\) for complex conjugation \(\tau\), including when \(\ell=2\).

Let \(E_0/\Q\) be the Galois extension cut out by the kernel of \(\prod_{i=1}^d\overline\rho_i\). Since \(|\cO_{K,\mu}/\mu^h|=\ell^{rh}\), we have \(|\GL_2(\cO_{K,\mu}/\mu^h)|<\ell^{4rh}\) and therefore \([E_0:\Q]\le\ell^{4drh}\). Define the explicit cyclotomic compositum
\begin{equation}\label{eq:compositum}
 E=E_0\Q(\zeta_{N\ell^j}).
\end{equation}
Then \(E/\Q\) is Galois, unramified outside the prime divisors of \(N\ell\), and satisfies
\[
 [E:\Q]\le\varphi(N\ell^j)\,\ell^{4drh}=\cB.
\]
Under GRH for \(\zeta_E\) and \(\zeta_{E(i)}\), Serre's effective Chebotarev density theorem \cite[Section~2.5, Theorem~6, pp.~135--136]{Serre81} (whose proof uses \(\zeta_{E(i)}\) only when \(2\mid N\ell\) is unramified in \(E\), case~(b) there, with the auxiliary quadratic field \(\Q(i)\)) applied to the conjugacy class of complex conjugation in \(\operatorname{Gal}(E/\Q)\) yields a prime \(p\nmid N\ell\) in this class with
\[
 p\le280\,[E:\Q]^2\left(\log[E:\Q]+\sum_{q\mid N\ell}\log q\right)^2
 \le280\,\cB^2(\log\cB+\log\cL)^2.
\]
On \(\Q(\zeta_{N\ell^j})\), complex conjugation acts by \(\zeta\mapsto\zeta^{-1}\), so \(p\equiv-1\pmod{N\ell^j}\). On each \(\overline\rho_i\), trace zero gives \(v_\mu(a_{f_i}(p))\ge h\).

Because \(p\nmid N\), every oldform translate \(b_t(z)=f_{i(t)}(m_t z)\) (\(m_t\mid N\)) is an eigenvector of \(T_p\) with the same eigenvalue \(a_{f_{i(t)}}(p)\). Write any \(\mu\)-integral \(f\in V\) as \(f=\sum_{t=1}^\delta\alpha_t b_t\). By Proposition~\ref{prop:denom}, \(v_\mu(\alpha_t)\ge-c\), so every term in
\[
 f\mid T_p=\sum_{t=1}^\delta\alpha_t a_{f_{i(t)}}(p)\,b_t
\]
has \(\mu\)-valuation at least \(-c+h=ej\). This proves \eqref{eq:hecke-mod}. If \(f\in V\cap\Q[[q]]\), then \(f\mid T_p\in\Q[[q]]\) (since \(p\equiv-1\pmod N\) implies \(\chi(p)=\chi(-1)\in\{\pm1\}\) and the integral-weight \(T_p\) formula preserves rationality), and \(v_\mu(x)=e\,v_\ell(x)\) for \(x\in\Q\) gives \(f\mid T_p\equiv0\pmod{\ell^j}\).
\end{proof}

\begin{remark}
The constant \(280\) in \eqref{eq:prime-bound} is Serre's explicit constant \cite[Theorem~6, p.~136]{Serre81} (credited there to Oesterl\'e). Adjoining \(\Q(\zeta_{N\ell^j})\) in \eqref{eq:compositum} makes explicit a step of \cite[Section~3]{Lichtenstein08}, where the action on roots of unity is used without adjoining their field to the extension whose degree enters the Chebotarev bound; we do not claim that his degree estimate fails.
\end{remark}

\begin{corollary}[Half-integral weight cusp forms]\label{cor:halfint}
Let \(\kappa\ge2\), let \(N\ge1\), and let \(g\in S_{\kappa+1/2}(\Gamma_0(4N),\chi)\) have algebraic coefficients in a number field that are integral at a prime \(\mu\mid\ell\). Construct the newform and Sturm-minor data \(d,c\) for the integral-weight space
\[
 V=S_{2\kappa}(\Gamma_0(2N),\chi^2)
\]
over a number field \(K\) containing the newform coefficients of \(V\), the values of \(\chi\), and the coefficients of \(g\) (setting \(d=c=0\) if \(V=0\)). Put \(e=e(\mu/\ell)\), \(r=[\cO_K/\mu:\F_\ell]\),
\[
 \cB=\varphi(4N\ell^j)\,\ell^{4dr(c+ej)},\qquad \cL=\rad(2N\ell).
\]
Under the same Dedekind-GRH input on \(E=E_0\Q(\zeta_{4N\ell^j})\), there exists a prime \(p\equiv-1\pmod{4N\ell^j}\) with \(p\le280\,\cB^2(\log\cB+\log\cL)^2\) such that
\begin{equation}\label{eq:halfint-mod}
 g\mid T_{p^2}\equiv0\pmod{\mu^{ej}}.
\end{equation}
If \(g\in\Q[[q]]\), then \(g\mid T_{p^2}\equiv0\pmod{\ell^j}\).
\end{corollary}
\begin{proof}
Since \(\kappa\ge2\), for every squarefree positive integer \(t\) the \(t\)-th Shimura lift \(S_t(g)=\sum_{n\ge1}A_t(n)q^n\) lies in \(V=S_{2\kappa}(\Gamma_0(2N),\chi^2)\) \cite{Shimura73}, with Fourier coefficients
\begin{equation}\label{eq:shimura-coeff}
 A_t(n)=\sum_{m\mid n}\chi(m)\left(\frac{(-1)^\kappa t}{m}\right)m^{\kappa-1}a_g\bigl(t(n/m)^2\bigr).
\end{equation}
Every factor \(\chi(m)\bigl(\frac{(-1)^\kappa t}{m}\bigr)m^{\kappa-1}\) is an algebraic integer in \(K\), so \(S_t(g)\) has \(\mu\)-integral coefficients.

If \(V=0\), then \(A_t(n)=0\) for all squarefree \(t\) and all \(n\ge1\); solving \eqref{eq:shimura-coeff} inductively in \(n\) gives \(a_g(tn^2)=0\) for every \(t,n\), so \(g=0\). Applying Serre's Theorem~6 directly to \(\Q(\zeta_{4N\ell^j})\) then gives the required prime \(p\equiv-1\pmod{4N\ell^j}\) with \(d=c=0\).

If \(V\ne0\), repeat the proof of Theorem~\ref{thm:hecke} using the enlarged cyclotomic compositum \(E=E_0\Q(\zeta_{4N\ell^j})\) (still unramified outside primes dividing \(2N\ell\)) to obtain \(p\equiv-1\pmod{4N\ell^j}\) annihilating every \(\mu\)-integral form in \(V\) modulo \(\mu^{ej}\) under \(T_p\). Since \(p\nmid 4N\), Shimura lifting commutes with Hecke operators:
\[
 S_t(g\mid T_{p^2})=S_t(g)\mid T_p\equiv0\pmod{\mu^{ej}}
\]
for every squarefree \(t\ge1\). Write \(h=g\mid T_{p^2}\). At \(n=1\), \eqref{eq:shimura-coeff} gives \(a_h(t)=A_t(1)\equiv0\pmod{\mu^{ej}}\). By strong induction on \(n\ge1\),
\[
 a_h(tn^2)=A_t(n)-\sum_{\substack{m\mid n\\m>1}}\chi(m)\left(\frac{(-1)^\kappa t}{m}\right)m^{\kappa-1}a_h\bigl(t(n/m)^2\bigr)\equiv0\pmod{\mu^{ej}}.
\]
Since every positive integer has a unique representation \(tn^2\) with \(t\) squarefree, this proves \eqref{eq:halfint-mod}. When \(g\in\Q[[q]]\), the congruence \(p\equiv-1\pmod{4N}\) gives \(\chi(p)=\chi(-1)\in\{\pm1\}\) and \(\chi(p^2)=1\), so the half-integral Hecke formula preserves rationality of \(g\mid T_{p^2}\), and \(v_\mu=e\,v_\ell\) yields \(g\mid T_{p^2}\equiv0\pmod{\ell^j}\).
\end{proof}

\section{Fixed weights cannot approximate a different weight}\label{sec:fixedweight}

We next prove Theorem~\ref{thm:fixedweight} and supply a finite negative control showing the exact precision loss of the fixed multiplier \(E_5^{5^\beta}\).

\begin{lemma}[Finite-dimensional \(\ell\)-adic closure]\label{lem:closure}
Let \(V\) be a finite-dimensional complex vector space of holomorphic functions on the upper half-plane admitting Fourier expansions at infinity, let \(H\in\Q[[q]]\), and fix an embedding \(\Qbar\hookrightarrow\C_\ell\). Suppose that for every integer \(j\ge1\) there exists \(g_j\in V\) with algebraic Fourier coefficients such that \(v_\ell(a_{g_j}(n)-a_H(n))\ge j\) for all \(n\), normalized by \(v_\ell(\ell)=1\). Then \(H\) is the Fourier expansion of an element of \(V\) with algebraic Fourier coefficients.
\end{lemma}
\begin{proof}
Choose a maximal \(\C\)-linearly independent subset \(b_1,\ldots,b_d\) among the \(g_j\). Since \(b_1,\ldots,b_d\) are linearly independent formal power series, there exist indices \(n_1,\ldots,n_d\) for which the matrix \(B=(a_{b_i}(n_r))_{1\le r,i\le d}\) is invertible. Its entries lie in a number field \(K\). Put
\[
 \alpha=B^{-1}(a_H(n_1),\ldots,a_H(n_d))^{\mathsf T}\in K^d.
\]
Writing \(g_j=\sum_{i=1}^d\alpha_{j,i}b_i\), Cramer's rule gives \(\alpha_j=B^{-1}(a_{g_j}(n_1),\ldots,a_{g_j}(n_d))^{\mathsf T}\to\alpha\) in \(\C_\ell^d\) as \(j\to\infty\). For every index \(n\), passing to the \(\ell\)-adic limit yields
\[
 a_H(n)=\lim_{j\to\infty}a_{g_j}(n)=\sum_{i=1}^d\alpha_i a_{b_i}(n)
\]
in \(\C_\ell\). Since both sides lie in \(\Qbar\) and the fixed embedding \(\Qbar\hookrightarrow\C_\ell\) is injective, the identity holds in \(\C\), so \(\sum_{i=1}^d\alpha_i b_i\in V\) has Fourier expansion \(H\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixedweight}]
The classical theta function \(\theta(z)=\sum_{a\in\Z}q^{a^2}\) belongs to \(M_{1/2}(\Gamma_0(4))\) with the standard theta multiplier \(j(\gamma,z)=(\frac{c}{d})\varepsilon_d^{-1}(cz+d)^{1/2}\) and trivial character, and \(\theta(25z)\) lies in \(M_{1/2}(\Gamma_0(100))\) with the same multiplier and character \((25/d)=1\). Hence \(H(z)=\theta(z)-\theta(25z)\in M_{1/2}(\Gamma_0(100))\). Moreover \(H\) is nonzero since \(a_H(1)=2\).

Suppose for contradiction that for every \(j\ge1\) there exists \(g_j\in S_{25/2}(\Gamma_0(100))\) with algebraic \(5\)-integral coefficients and \(g_j\equiv H\pmod{5^j}\). Applying Lemma~\ref{lem:closure} to \(V=S_{25/2}(\Gamma_0(100))\) places \(H\) in \(S_{25/2}(\Gamma_0(100))\). Evaluating both transformation laws of \(H\) at \(\gamma=\bigl(\begin{smallmatrix}1&0\\100&1\end{smallmatrix}\bigr)\in\Gamma_0(100)\), where \(j(\gamma,z)=(100z+1)^{1/2}\), gives
\[
 (100z+1)^{1/2}H(z)=H(\gamma z)=(100z+1)^{25/2}H(z),
\]
whence \(((100z+1)^{12}-1)H(z)=0\) identically on the upper half-plane. Neither factor vanishes identically, a contradiction. (The proof does not even use cuspidality of \(g_j\).)
\end{proof}

\begin{proposition}[Exact negative control on \(E_5^{5^\beta}\)]\label{prop:e5control}
Set \(E_5(z)=\eta(z)^{25}/\eta(25z)\) and \(H(z)=\theta(z)-\theta(25z)\). For every integer \(\beta\ge0\), the coefficient of \(q^6\) in \(H(E_5^{5^\beta}-1)\) has \(5\)-adic valuation exactly \(\beta+1\). In particular, \(H E_5^{5^\beta}\not\equiv H\pmod{5^{\beta+2}}\).
\end{proposition}
\begin{proof}
Direct expansion of \(E_5(z)=\prod_{n\ge1}(1-q^n)^{25}/(1-q^{25n})\) gives
\[
 E_5=1-25q+275q^2-1700q^3+6050q^4-9405q^5+O(q^6).
\]
Writing \(U=E_5-1\in 5\Z[[q]]\), the coefficients of \(q,q^2,q^3,q^4\) in \(U\) are divisible by \(25\), while \([q^5]U=-9405=-5\cdot1881\) has \(v_5(-9405)=1\). For every integer \(r\) with \(2\le r\le5^\beta\), we have
\[
 v_5\binom{5^\beta}{r}=\beta-v_5(r),\qquad r-v_5(r)\ge2
\]
(for \(r<5\) this is \(r\ge2\); for \(r\ge5^k\) with \(k=v_5(r)\ge1\), \(r-k\ge5^k-k\ge4\)). Because \(U^r\in5^r\Z[[q]]\), every term with \(r\ge2\) in \((1+U)^{5^\beta}-1\) lies in \(5^{\beta+2}\Z[[q]]\). Hence
\[
 E_5^{5^\beta}-1\equiv5^\beta U\pmod{5^{\beta+2}\Z[[q]]},
\]
which holds with equality for \(\beta=0\). Consequently \(v_5([q^5](E_5^{5^\beta}-1))=\beta+1\) and \(v_5([q^2](E_5^{5^\beta}-1))\ge\beta+2\). Since \(H=2q+2q^4+O(q^9)\), the coefficient of \(q^6\) in \(H(E_5^{5^\beta}-1)\) equals \(2[q^5](E_5^{5^\beta}-1)+2[q^2](E_5^{5^\beta}-1)\), which has \(5\)-adic valuation exactly \(\beta+1\).
\end{proof}

\section{Modulus-dependent cusp multipliers for every odd prime}\label{sec:multiplier}

Let \(\ell\ge3\) be an odd prime and let \(N\) be a positive integer divisible by \(4\) with \(\ell\nmid N\). Let \(f\) be a weakly holomorphic modular form of half-integral weight \(k/2\) (\(k\) odd), level \(N\), character \(\chi\), and algebraic \(\ell\)-integral Fourier coefficients in a fixed number field. For \(m\ge1\), define the depleted form
\begin{equation}\label{eq:depletion}
 f_m=f\mid U_{\ell^m}-f\mid U_{\ell^{m+1}}V_\ell=\sum_{\ell\nmid n}a_f(\ell^m n)q^n.
\end{equation}
Let \(\psi_\ell(d)=(\frac{\ell}{d})\) denote the even Kronecker character of conductor dividing \(4\ell\). When \(\ell\equiv3\pmod4\), \(\psi_\ell\) must not be replaced by the odd Legendre character \((d/\ell)\): under the theta multiplier \(j(\gamma,z)\), applying \(\gamma=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\Gamma_0(4\ell)\) to \(\theta(\ell z)=\theta\mid U_\ell\) gives \(\theta(\ell\gamma z)=(\frac{\ell}{d})j(\gamma,z)\theta(\ell z)\), an even character (matching the parity requirement at \(-I\)). Since \(4\mid N\), the conductor of \(\psi_\ell\) divides \(N\ell\).

By Treneer's cusp-expansion projection \cite[Proposition~3.7, pp.~37--40]{TreneerThesis}, there exists an effectively choosable integer \(m\ge1\) (determined by the finitely many principal parts of \(f\) at the cusps of \(\Gamma_1(N)\): writing cusp exponents as \((4n+r)/(4h)\) with \(h\mid N\) and \(r\in\{0,1,2,3\}\), taking \(\ell^m\) larger than every negative numerator magnitude forces every exponent surviving the \(U_{\ell^m}\) projection \(\ell^m\mid4n+r\) to be nonnegative, and subtracting \(f\mid U_{\ell^{m+1}}V_\ell\) kills the constant terms) such that \(f_m\) is a weakly holomorphic form of weight \(k/2\), level \(N\ell^2\), and character \(\chi\psi_\ell^{km}\) that vanishes at every cusp \(a/c\) of \(\Gamma_0(N\ell^2)\) with \(\ell^2\mid c\).

Define the eta quotient \(E_\ell\) and its even integer weight \(w_\ell\) by
\begin{equation}\label{eq:eta-def}
 E_\ell(z)=
 \begin{cases}
  \eta(z)^{\ell^2}/\eta(\ell^2 z),&\ell\ge5,\\
  \eta(z)^{27}/\eta(9z)^3,&\ell=3,
 \end{cases}
 \qquad
 w_\ell=
 \begin{cases}
  (\ell^2-1)/2,&\ell\ge5,\\
  12,&\ell=3.
 \end{cases}
\end{equation}

\begin{theorem}[Modulus-dependent cusp-form lift for all odd primes]\label{thm:multiplier}
For every odd prime \(\ell\ge3\), \(E_\ell\) is a holomorphic modular form in \(M_{w_\ell}(\Gamma_0(\ell^2))\) of trivial character, vanishing precisely at the cusps \(a/c\) with \(\ell^2\nmid c\), and satisfying
\begin{equation}\label{eq:eta-cong}
 E_\ell^{\ell^\beta}\equiv1\pmod{\ell^{\beta+1}\Z[[q]]}
\end{equation}
for every \(\beta\ge0\) (and modulo \(3^{\beta+2}\) when \(\ell=3\)). Let \(a_s,b_s\) be the orders of \(f_m\) and \(E_\ell\) at each cusp \(s\) of \(\Gamma_0(N\ell^2)\) in a common local parameter. For any integer \(j\ge1\), choose \(\beta\ge j-1\) satisfying the finitely many inequalities
\begin{equation}\label{eq:beta-cond}
 a_s+\ell^\beta b_s>0\quad\text{at every cusp }s\text{ with }b_s>0,
 \qquad \frac{k}{2}+\ell^\beta w_\ell\ge\frac52.
\end{equation}
Then
\begin{equation}\label{eq:gj-cusp}
 g_j=f_m E_\ell^{\ell^\beta}\in S_{k/2+\ell^\beta w_\ell}(\Gamma_0(N\ell^2),\chi\psi_\ell^{km}),
 \qquad g_j\equiv f_m\pmod{\ell^j}.
\end{equation}
\end{theorem}
\begin{proof}
We check the Gordon--Hughes--Newman eta-quotient criteria for \(E_\ell\) at level \(\ell^2\).
\begin{itemize}
\item For \(\ell\ge5\): the two congruence sums are \(\ell^2\cdot1+(-1)\cdot\ell^2=0\) and \(\ell^2\cdot\ell^2+(-1)\cdot1=\ell^4-1\), both divisible by \(24\) since \(24\mid(\ell^2-1)\). The character product is \(1^{\ell^2}(\ell^2)^{-1}=\ell^{-2}\), a rational square, giving trivial character. The weight \(w_\ell=(\ell^2-1)/2\) is divisible by \(4\), hence even. At a cusp \(a/c\) of \(\Gamma_0(N\ell^2)\), the order of vanishing is a positive width factor times
\[
 \ell^2-\frac{\gcd(c,\ell^2)^2}{\ell^2},
\]
which is strictly positive when \(\ell^2\nmid c\) and zero when \(\ell^2\mid c\).
\item For \(\ell=3\): the congruence sums at level \(9\) are \(27\cdot1-3\cdot9=0\) and \(27\cdot9-3\cdot1=240=10\cdot24\); the weight is \((27-3)/2=12\) (even); and the character product is \(9^{-3}=3^{-6}\), a rational square, giving trivial character. At a cusp \(a/c\), the order of vanishing is a positive width factor times
\[
 27-\frac{3\gcd(c,9)^2}{9}=3\left(9-\frac{\gcd(c,9)^2}{9}\right),
\]
which is again strictly positive when \(9\nmid c\) and zero when \(9\mid c\).
\end{itemize}
For the \(q\)-expansion congruence, \((1-q^n)^{\ell^2}\equiv1-q^{\ell^2 n}\pmod\ell\) shows that \(\eta(z)^{\ell^2}/\eta(\ell^2 z)\in1+\ell\Z[[q]]\) for every odd prime \(\ell\). For \(\ell=3\), \(E_3=(\eta(z)^9/\eta(9z))^3\in1+9\Z[[q]]\). If \(F\in1+\ell^a\Z[[q]]\) with \(a\ge1\), the binomial theorem gives \(F^\ell\in1+\ell^{a+1}\Z[[q]]\); induction yields \eqref{eq:eta-cong} (and \(E_3^{3^\beta}\equiv1\pmod{3^{\beta+2}}\)).

Since \(w_\ell\) is even and \(E_\ell\) has trivial character, multiplying \(f_m\) by \(E_\ell^{\ell^\beta}\) preserves the character \(\chi\psi_\ell^{km}\) and raises the weight to \(k/2+\ell^\beta w_\ell\). At cusps with \(\ell^2\mid c\), \(b_s=0\) and \(f_m\) already vanishes; at cusps with \(\ell^2\nmid c\), \(b_s>0\) and \eqref{eq:beta-cond} forces \(a_s+\ell^\beta b_s>0\). Hence \(g_j\) is a cusp form. Finally, \(\beta\ge j-1\) and \eqref{eq:eta-cong} give \(E_\ell^{\ell^\beta}\equiv1\pmod{\ell^j}\), whence \(g_j\equiv f_m\pmod{\ell^j}\).
\end{proof}

\section{Effective mock-theta congruences and arithmetic progressions}\label{sec:mock}

Keep the hypotheses of Theorem~\ref{thm:mock}: \(f=f^++f^-\) has weight \(1/2\), level \(N_0\) (\(4\mid N_0\)), character \(\chi\), algebraic \(\ell\)-integral holomorphic coefficients \(a^+(n)\), and nonholomorphic part supported on \(-\delta_s a^2\) (\(1\le s\le h_0\), \(a\ge1\)). Let \(\ell\ge3\) be an odd prime with \(\ell\nmid N_0\), let \(j\ge1\), and choose a prime \(Q\nmid N_0\ell\prod_{s=1}^{h_0}\delta_s\) with \((\delta_s/Q)=1\) for all \(s\) (for instance, searching primes \(Q\equiv1\pmod{8N_0\ell\prod_s\delta_s}\) terminates by Dirichlet's theorem). Set \(\psi=(\cdot/Q)\) and define
\begin{equation}\label{eq:fhat}
 \widehat f=\frac12\bigl(f\otimes\psi\otimes\psi-\psi(-1)\,f\otimes\psi\bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mock}]
Twisting multiplies the \(n\)-th Fourier coefficient by \(\psi(n)\). At every negative index \(n=-\delta_s a^2\) in the support of \(f^-\), either \(Q\mid a\) (so \(\psi(n)=0\)) or \(\psi(n)=\psi(-1)(\delta_s/Q)\psi(a)^2=\psi(-1)\), and in both cases \(\psi(n)^2-\psi(-1)\psi(n)=0\). Thus \(\widehat f\) is weakly holomorphic. By the standard twist level formula \cite[Lemma~2, p.~105]{AFFG13} applied twice, starting from \(Q\nmid N_0\), the level rises first to \(\operatorname{lcm}(N_0Q,Q^2)=N_0Q^2\) and then to \(\operatorname{lcm}(N_0Q^3,Q^2)=N_0Q^3=N\), with the same character \(\chi\) (as \(\psi^2\) is trivial mod \(Q\)). For positive integers \(n\),
\begin{equation}\label{eq:fhat-coeff}
 a_{\widehat f}(n)=
 \begin{cases}
  a^+(n),&(-n/Q)=-1,\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
Since \(\ell\) is odd, \(1/2\) is \(\ell\)-integral, so \(\widehat f\) has \(\ell\)-integral algebraic coefficients in the same number field.

Apply Theorem~\ref{thm:multiplier} to \(\widehat f\) (with \(k=1\) and level \(N=N_0Q^3\), still divisible by \(4\) and coprime to \(\ell\)). This yields \(m\ge1\), \(\beta\ge j-1\), and a cusp form
\[
 g_j\in S_{\kappa+1/2}(\Gamma_0(M),\xi),\qquad
 M=N\ell^2,\quad \xi=\chi\psi_\ell^m,\quad \kappa=\ell^\beta w_\ell\ge2,
\]
satisfying \(g_j\equiv\widehat f_m\pmod{\ell^j}\), hence modulo \(\mu^{ej}\). Note that \(4\mid M\), so Corollary~\ref{cor:halfint} applies to \(g_j\) with integral-weight target space \(V=S_{2\kappa}(\Gamma_0(M/2),\xi^2)\), producing a prime \(p\equiv-1\pmod{M\ell^j}\) satisfying \eqref{eq:mock-prime} and \(g_j\mid T_{p^2}\equiv0\pmod{\mu^{ej}}\) (including the case \(V=0\), where \(d=c=0\) and \(g_j=0\)).

For any integer \(n\ge1\) with \((n,p\ell)=1\), examine the \((pn)\)-th Fourier coefficient of \(g_j\mid T_{p^2}\):
\[
 a_{g_j\mid T_{p^2}}(pn)
 =a_{g_j}(p^3n)+\xi(p)\left(\frac{(-1)^\kappa pn}{p}\right)p^{\kappa-1}a_{g_j}(pn)
 +\xi(p^2)p^{2\kappa-1}a_{g_j}(n/p).
\]
The middle Legendre symbol is zero, and \(n/p\notin\Z\) makes the last term zero. Hence \(a_{g_j}(p^3n)=a_{g_j\mid T_{p^2}}(pn)\equiv0\pmod{\mu^{ej}}\). Because \((p^3n,\ell)=1\), combining \(g_j\equiv\widehat f_m\pmod{\mu^{ej}}\), \eqref{eq:depletion}, and \eqref{eq:fhat-coeff} gives
\[
 a^+(\ell^m p^3n)=a_{\widehat f}(\ell^m p^3n)=a_{\widehat f_m}(p^3n)\equiv a_{g_j}(p^3n)\equiv0\pmod{\mu^{ej}}
\]
whenever \((-\ell^m p^3n/Q)=-1\), proving \eqref{eq:mock-cong}. For rational coefficients, \(v_\mu=e\,v_\ell\) gives the congruence modulo \(\ell^j\).
\end{proof}

\begin{proposition}[Explicit arithmetic progressions]\label{prop:prog}
In the setting of Theorem~\ref{thm:mock}, choose a positive integer \(u\) coprime to \(p\ell\) with \((-\ell^m p^3 u/Q)=-1\). Then for every integer \(t\ge0\),
\[
 a^+\bigl(\ell^m p^3 u+\ell^{m+1}p^4 Q t\bigr)\equiv0\pmod{\mu^{ej}}.
\]
If moreover \(f^+(z)=q^\tau A(q^\delta)\) for a power series \(A(q)=\sum_{t\ge0}a_A(t)q^t\) with \(\delta\mid N_0\), then one may also impose \(\ell^m p^3 u\equiv\tau\pmod\delta\) with \(\ell^m p^3 u\ge\tau\), yielding
\[
 a_A\!\left(\frac{\ell^m p^3 u-\tau}{\delta}+\ell^{m+1}p^4 Q t\right)\equiv0\pmod{\mu^{ej}}
 \qquad(t\ge0).
\]
\end{proposition}
\begin{proof}
Because \(p\equiv-1\pmod{M\ell^j}\) and \(N_0 Q^3\ell^2=M\), the primes \(p,\ell,Q\) are pairwise distinct and all three are coprime to \(\delta\mid N_0\). The Chinese remainder theorem therefore supplies a positive integer \(u\) coprime to \(p\ell\) with \((-\ell^m p^3 u/Q)=-1\); setting \(n=u+p\ell Q t\) preserves \((n,p\ell)=1\) and \((-\ell^m p^3 n/Q)=-1\) for all \(t\ge0\), giving the first progression from \eqref{eq:mock-cong}. When \(f^+(z)=q^\tau A(q^\delta)\), coprimality of \(\ell^m p^3\) and \(p\ell Q\) to \(\delta\) lets us simultaneously impose \(\ell^m p^3 u\equiv\tau\pmod\delta\) and increase \(u\) modulo \(\delta p\ell Q\) so that \(\ell^m p^3 u\ge\tau\); taking \(n=u+\delta p\ell Q t\) and dividing indices by \(\delta\) gives the second progression.
\end{proof}

\section*{Authorship and verification}
GPT-6 Astra (OpenAI, ChatGPT Pro mode) produced the original counterexamples, explicit prime bounds, and proofs in the two source manuscripts. Gemini~4 Neon (Google, extra high effort) unified them into this paper, tightened the proofs and exposition, and independently verified all finite arithmetic calculations in Section~\ref{sec:weight24} (the \(q\)-expansions of \(E_4^3\Delta\) and \(\Delta^2\), the \(T_2\)-matrix \(M\), its characteristic polynomial, and primality of \(144169\)), Proposition~\ref{prop:e5control} (for \(\beta=0,1,2,3,4\)), and the \(q\)-expansion congruence \(E_3\equiv1\pmod9\). Claude Opus 5.5 (Anthropic, effort max) read the whole paper, checked every proof, and compared equation~(2.2) and Theorem~3 of \cite{AFFG13}, and their statement of Lichtenstein's bound, with the published text. No human has checked this paper. All proofs in this paper are self-contained. This text is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}.

{\raggedright

}

\begin{thebibliography}{9}
\bibitem{Alpoge26} L.~Alp\"oge and a collaborator, \emph{Announced theorem statements} (Lean statement files), 7 December 2026, \url{https://alpo.ge/statements_only}, file \texttt{ExtendedRiemannHypothesis.lean} (full proofs forthcoming).
\bibitem{AFFG13} N.~Andersen, H.~Friedlander, J.~Fuller, and H.~Goodson, \emph{Effective congruences for mock theta functions}, Mathematics \textbf{1} (2013), no.~3, 100--110, \href{https://doi.org/10.3390/math1030100}{doi:10.3390/math1030100}; especially Lemma~2, equation~(2.2), Theorem~3, and Theorem~5, pp.~105--107.
\bibitem{Lichtenstein08} S.~Lichtenstein, \emph{The effective Chebotarev density theorem and modular forms modulo \(\mathfrak m\)}, Proc. Amer. Math. Soc. \textbf{136} (2008), no.~10, 3419--3428, \href{https://doi.org/10.1090/S0002-9939-08-09333-7}{doi:10.1090/S0002-9939-08-09333-7}; definition p.~3420, Lemma~2.1 p.~3423, Theorems~1.1--1.2 pp.~3421, 3424--3425.
\bibitem{Serre81} J.-P.~Serre, \emph{Quelques applications du th\'eor\`eme de densit\'e de Chebotarev}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{54} (1981), 123--201, \href{https://doi.org/10.1007/BF02698692}{doi:10.1007/BF02698692}; open scan \url{https://www.numdam.org/item/PMIHES_1981__54__123_0/}, Section~2.5, Theorem~6, pp.~135--136.
\bibitem{Shimura73} G.~Shimura, \emph{On modular forms of half integral weight}, Ann. of Math. (2) \textbf{97} (1973), no.~3, 440--481, \href{https://doi.org/10.2307/1970831}{doi:10.2307/1970831}.
\bibitem{TreneerThesis} S.~Treneer, \emph{Congruences for the coefficients of weakly holomorphic modular forms}, Ph.D. dissertation, University of Illinois at Urbana-Champaign, 2006, UMI~3243013, \url{https://www.ideals.illinois.edu/items/88152}; Chapter~3, Section~3.1, Proposition~3.7 and p.~41.
\bibitem{Treneer06} S.~Treneer, \emph{Congruences for the coefficients of weakly holomorphic modular forms}, Proc. London Math. Soc. (3) \textbf{93} (2006), no.~2, 304--324, \href{https://doi.org/10.1112/S0024611506015814}{doi:10.1112/S0024611506015814}.
\end{thebibliography}
\end{document}